\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=29mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,microtype,hyperref}
\hypersetup{hidelinks,pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newsavebox{\statementbox}
\newenvironment{resultbox}{\par\nopagebreak\addvspace{6pt}\noindent
\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{.4pt}%
\begin{lrbox}{\statementbox}\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}\begin{theorem}}%
{\end{theorem}\end{minipage}\end{lrbox}\fbox{\usebox{\statementbox}}\par\smallskip}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}

\newcommand{\diag}{\operatorname{diag}}
\allowdisplaybreaks
\newcommand{\EE}{\mathbb E}
\newcommand{\B}{\mathcal B}
\newcommand{\I}{\mathcal I}
\newcommand{\D}{\mathcal D}
\newcommand{\pv}{\operatorname{pv}}

\title{A Szeg\H{o}-type law for individual eigenvalues of weighted Cauchy matrices}
\author{Sultan Zhanakhmetov\\\small Independent researcher, Almaty, Kazakhstan}
\date{January 1, 2027}
\begin{document}
\maketitle
\begin{abstract}
We compare corresponding eigenvalues of two positive Cauchy matrices on the same analytic midpoint grid. Under a strict concavity condition, the logarithmic shift is the average of the log weight against the derivative of a constrained equilibrium measure. The comparison is uniform from any positive index fraction through the smallest eigenvalue, including grids that touch zero. For analytic weights we obtain an explicit quadratic correction in the interior. Its extraction uses cancellation at a simple zero of a bilateral series. The next term is odd in the log weight and does not vanish in general.
\end{abstract}

\section{Which part of a weight does one eigenvalue see?}\label{intro}
Multiplying every quadrature weight by the same number multiplies every eigenvalue by that number. If we increase the weights smoothly on just a short interval, which eigenvalues respond most strongly? The answer depends on a moving interval. Within it, points near its ends receive especially high weight.

Let $z$ be real analytic on $[0,1]$, with $z(0)\ge0$ and $z'>0$ throughout. Put $\I=[z(0),z(1)]$ and, for $0\le i<N$, set
\[
 t_i=(i+1/2)/N,\qquad x_i=z(t_i),\qquad d_i=z'(t_i)/N.
\]
For a positive continuous function $w$ on $\I$ let
\[
 K_N(w)_{ij}=\frac{\sqrt{d_iw(x_i)d_jw(x_j)}}{x_i+x_j},
 \qquad b=\log w,\qquad s_k=\frac{k-1/2}{N}.
\]
A weight specified in the grid parameter is composed with $z^{-1}$ first.
Write $\lambda_1(w)\ge\cdots\ge\lambda_N(w)>0$ and
$g_k(b)=\log(\lambda_k(w)/\lambda_k(1))$. Positivity follows from the Gram representation by exponentials on the positive half-line.

\subsection{The averaging measure}
Let $\gamma=(z^{-1})'(x)\dd x$ and set
\[
 G(x,y)=\log\frac{x+y}{|x-y|},\quad
 G\eta(x)=\int G(x,y)\dd\eta(y),\quad
 I(\eta)=\int G\eta\dd\eta,\quad V=2G\gamma .
\]
We assume $V''<0$ in the interior of $\I$. For $0<s<1$, let $\nu_s$ minimize $I$ under $0\le\nu_s\le\gamma$ and $\nu_s(\I)=s$. The unoccupied mass $\eta_{1-s}=\gamma-\nu_s$ is called the hole measure. The one-band result of \cite[Section 3]{grid} places its support on a single interval $[u,v]\Subset\I^\circ$. Both endpoints depend on $s$. Define
\[
 \mu_s(\dd x)=\frac{\mathbf1_{(u,v)}(x)\dd x}
 {Z_s\sqrt{(x^2-u^2)(v^2-x^2)}},\qquad L(s;b)=\int b\dd\mu_s ,
\]
where $Z_s$ makes the mass one. At $s=1$ put $\mu_1=\delta_{x_*}$, where $x_*$ is the unique maximum point of $V$.

\begin{resultbox}\label{lead}
For each fixed continuous $b$ and each $0<\delta<1$, uniformly in $s_k\ge\delta$,
\begin{equation}\label{one}
 g_k(b)=L(s_k;b)+o(1),\qquad \mu_s=\partial_s\nu_s\quad(0<s<1).
\end{equation}
The derivative is weak. In particular, for every $j=N-k=o(N)$ the eigenvalue ratio tends to $w(x_*)$.
\end{resultbox}

\subsection{An eight-point example}
Take $z(t)=1/2+t$ and $b(x)=4x$. The entries of the weighted matrix are the unweighted entries multiplied by $e^{2(x_i+x_j)}$. Table~\ref{tiny} compares direct diagonalization with the leading prediction. Section~\ref{tests} gives the scalar equations used to compute the endpoints.
\begin{table}[ht]
\centering
\begin{tabular}{rrrrrr}\toprule
$k$&$s_k$&$u$&$v$&$L(s_k;b)$&$g_k(b)$\\\midrule
4&0.4375&0.58293&1.46976&3.90132&3.84087\\
8&0.9375&0.94033&1.27113&4.39801&4.29053\\\bottomrule
\end{tabular}
\caption{Logarithmic shifts at $N=8$. All entries are rounded.}\label{tiny}
\end{table}
\begin{figure}[ht]
\centering\includegraphics[width=.94\linewidth]{band.pdf}
\caption{The shaded interval supports the holes. The curve shows the density of $\mu_{s_k}$, clipped at six to display its interior. Dots mark the same eight nodes in both panels. The band contracts toward $\sqrt{5/4}$.}
\end{figure}

\subsection{The first correction}
Write $A=u^2$, $D=v^2$, $\varpi(t)=(t-A)(D-t)$ and
$\alpha(\dd t)=\dd t/(\pi\sqrt{\varpi(t)})$ on $(A,D)$. Thus $\alpha$ is an arcsine probability in the squared coordinate. Define
\[
 J_b(t)=-\frac{b(\sqrt t)-L(s;b)}{4\sqrt t},
 \qquad \mathcal J_b(t)=\int\frac{J_b(r)-J_b(t)}{r-t}\dd\alpha(r).
\]
The quotient on the diagonal is $J_b'(t)$.

\begin{resultbox}\label{strong}
For real analytic $b$ on $\I$ and $s=s_k$ in a compact subinterval of $(0,1)$,
\begin{equation}\label{two}
 g_k(b)=L(s;b)+\frac{\partial_s\B(s;b)}{N}
 +O\left(\frac{\eps_N}{N}+\frac1{N^2}\right),
\end{equation}
where $\eps_N=o(1)$ measures unweighted ratio errors in Section~\ref{roots}, and
\begin{equation}\label{three}
 \B(s;b)=-\frac12\int \varpi(t)b'(\sqrt t)\mathcal J_b(t)\dd\alpha(t).
\end{equation}
Here $b'$ is a physical derivative and $\partial_s$ differentiates the entire expression, including both endpoints.
\end{resultbox}
The first term is linear in $b$, the second quadratic. Section~\ref{parity} obtains a sharper bound using a fixed-parameter expansion and describes the odd dependence of the next coefficient on $b$. Neither correction is asserted uniformly at the endpoints.

\paragraph{Strategy.}
The elementary symmetric functions of the eigenvalues are sums of principal minors. Passing to the complementary minors confines the relevant variables to a region with room between the particles. This makes an exponentially accurate quadrature possible. Integration by parts then evaluates the change of each sum. To recover a single level we compare two characteristic determinants at the same scale. A term of order $N^{-1}$ survives in their difference but vanishes at the limiting zero. At the bottom we instead work with a small principal block of the inverse.

\paragraph{Relation to earlier work.}
Small eigenvalues of Hankel matrices were studied by Widom and Wilf \cite{ww}. Beckermann and Townsend \cite{bt} give bounds on singular value decay for matrices with displacement structure, including Cauchy matrices. Our question concerns the relative motion of a specified level under a change of weight.

We use the unweighted geometry and adjacent coefficient estimates of \cite{grid}, which build on \cite{middle}. The individual comparison in \cite{hankel} concerns moment matrices. The weighted Fourier block problem \cite{fourier} also leads to a level-dependent average of the log weight. There the averaging measure is obtained from a commuting operator. Here we identify the measure directly by differentiating the equilibrium with respect to mass. The Cauchy determinant gives a direct route to the weight dependence. We use the continuous expansion of Borot, Guionnet and Kozlowski \cite{bgk} only in Section~\ref{parity}. The first two theorems use the estimates proved below and the stated unweighted inputs.

\begin{center}\footnotesize
\begin{tabular}{ll}\toprule
Symbol & Role\\\midrule
$s_k$, $s=l/N$ & level midpoint and coefficient fraction, respectively\\
$m=N-l$, $d=m/N$ & number and fraction of holes\\
$\nu_s,\eta_d,\sigma_d$ & particles, holes and probability $\eta_d/d$\\
$\mu_s,\alpha$ & response measure and auxiliary arcsine probability\\
$E_l,r_l$ & symmetric function and unweighted adjacent ratio\\
$U,I_m[f]$ & integration interval and tilted integral\\
$P,\xi$ & empirical probability and $P-\sigma_d$\\
$g_k(b),L(s;b)$ & log eigenvalue shift and its limiting average\\
$S,\tau,\mathsf q$ & band level, derivative $S'$ and nome $e^{-\tau}$\\
$A,D,\varpi$ & squared endpoints and $(t-A)(D-t)$\\
$\chi,\chi_3$ & midpoint corrections in the inverse diagonal\\
$B_d,\B$ & quadratic form in hole and particle coordinates\\
$A_F,\D_d,D_{2,d}$ & tilted mean coefficient and two log integral coefficients\\
$D_b,\mathcal A$ & order $N^{-1}$ in $T_l$ and order $N^{-2}$ in $g_k$\\
\bottomrule\end{tabular}
\end{center}

\section{Motion of the band}\label{geometry}
We need to differentiate a constrained minimizer even though its active set changes. Squaring the physical coordinate reduces the equation on the band to a finite Hilbert transform. This also explains the two square roots in the response measure.

We recall precisely the geometric input of \cite[Section 3]{grid}. For interior masses the density of $\eta_d$ is a positive analytic multiple of $\sqrt{(x-u)(v-x)}$ on its band, strictly below the grid density. The endpoints are continuous. The function $V-2G\eta_d=2G\nu_s$ equals a constant $S(s)$ on the band and is strictly smaller off it. The gap away from the band and the density slack persist locally in mass. The band shrinks to $x_*$ as $d\downarrow0$. These properties apply also at contact $z(0)=0$.

The first task is to justify differentiation of the endpoints. The same calculation identifies the derivative without requiring a numerical derivative of a density.
\begin{lemma}\label{motion}
The endpoints and $S$ are locally real analytic in $0<s<1$. We have $\partial_d\eta_d=\mu_{1-d}$ and $S'(s)>0$.
\end{lemma}
\begin{proof}
\textbf{Step 1. Invert the interior equation.}
Let $\psi(t)$ be the density of $\eta_d$ with respect to $\dd x$, evaluated at $\sqrt t$. Differentiating the level condition in $x$ gives
\[
 \pv\int_A^D\frac{\psi(t)}{r-t}\dd t=f(r),\qquad f(r)=-V'(\sqrt r)/2 .
\]
Indeed $\partial_xG(x,y)=-2y/(x^2-y^2)$. For nearby trial endpoints set $c_f=\alpha(f)$, writing $\alpha(f)$ for integration. Then
\[
 \psi(t)=\frac{\sqrt{\varpi(t)}}{\pi}
 \int\frac{f(r)-f(t)}{r-t}\dd\alpha(r)
\]
solves the equation with right side $f-c_f$. To see this, take the square root $\mathcal R(Z)=\sqrt{(Z-A)(Z-D)}\sim Z$ at infinity. The function
\[
 \mathcal R(Z)\int\frac{f(t)-c_f}{Z-t}\dd\alpha(t)
\]
decays at infinity, has boundary average $f-c_f$ and jump equal to that of the Cauchy transform of the displayed density. Conversely, dividing the transform of the true soft-edge density by $\mathcal R$ gives the Cauchy transform of $f\alpha$ by its jump and its integrable endpoint singularities. The decay $O(Z^{-2})$ forces $c_f=0$.

\textbf{Step 2. Check the two endpoint equations.}
The equations $c_f=0$ and $\int_A^D\psi(t)\dd t/(2\sqrt t)=d$ are analytic after an affine change to a fixed interval. In the kernel of their Jacobian, the density variation has at worst inverse square roots and zero finite transform. Differentiation is valid first away from the cut by integrability, then on its interior by the boundary formula. Multiplication of the varied transform by $\mathcal R$ removes the jump and leaves removable endpoint singularities and a bounded limit at infinity. Hence the variation is a multiple of the arcsine density. Its physical mass is zero, so it vanishes. The two inverse square root coefficients are nonzero multiples of the respective endpoint variations since the original edge factors are positive. Both variations therefore vanish. The analytic implicit function theorem applies.

\textbf{Step 3. Vary the mass.}
For differentiation in $d$ the same argument gives physical mass one. Returning to $x$ yields exactly $\mu_s$. This proves the derivative in \eqref{one}. Evaluate the level at any fixed interior point common to neighboring bands. Integration against the differentiated density gives $S'=2G\mu_s>0$ there. Analyticity follows by splitting off a fixed neighborhood of that point, where the logarithmic singularity is fixed and the density analytic, and changing variables at the moving edges.
\end{proof}

\section{From weighted minors to integrals}\label{quad}
A weight on the original matrix changes the sign of its logarithm in a complementary minor. We keep the grid fixed throughout. The first midpoint correction to the inverse diagonal is small for one node, but the sum contains order $N$ nodes.

\subsection{Exact complementary minors}
Write $E_l(w)=e_l(K_N(w))$ and $T_l=\log(E_l(w)/E_l(1))$.
For $m=N-l$ the identity for complementary minors gives
\[
 E_l(w)=\det K_N(1)\,e^{\sum_i b(x_i)}e_m(K_N(w)^{-1}).
\]
Cauchy's determinant applied to the complementary index set gives
\[
 e_m(K_N(w)^{-1})=(4\pi^2)^{-m}
 \sum_{|J|=m}\prod_{i\in J}\frac{v_i e^{-b(x_i)}}{2x_i}
 \prod_{\substack{i<j\\i,j\in J}}\left(\frac{x_i-x_j}{x_i+x_j}\right)^2 ,
\]
\[
 v_i=\frac{4\pi^2}{d_i}\left(2x_i\prod_{j\ne i}
 \frac{x_i+x_j}{|x_i-x_j|}\right)^2 .
\]
In particular $v_i$ is independent of $b$. On an interior compact interval put
\[
 H(t,y)=\log\frac{(z(t)+z(y))(t-y)}{z(t)-z(y)},\qquad
 12\,\chi(z(t))=t^{-1}+(1-t)^{-1}-H_y(t,1)+H_y(t,0).
\]
The removable diagonal in $H$ is filled by continuity.

We record the midpoint expansion to one additional order for later use. Its coarse version will also control the bottom of the spectrum.
\begin{lemma}\label{diag}
Uniformly over all nodes, $\log v_i=NV(x_i)+O(\log N)$. On compact interior intervals there is an analytic $\chi_3$ such that
\[
 \log(v_i/d_i)=NV(x_i)+\chi(x_i)/N+\chi_3(x_i)/N^3+O(N^{-5}).
\]
\end{lemma}
\begin{proof}
Separate $G(z(t),z(y))=H(t,y)-\log|t-y|$. The omitted diagonal of $H$ is $\log(2x_i/z'(t_i))$. The singular product is
\[
 \prod_{j\ne i}|t_i-t_j|
 =N^{1-N}\Gamma(Nt_i+1/2)\Gamma(N(1-t_i)+1/2).
\]
For the smooth sum use midpoint Euler--Maclaurin. At order $N^{-1}$ it contributes $-[H_y(t,1)-H_y(t,0)]/12$ after doubling. In $\log\Gamma(X+1/2)$ the first inverse power is $-1/(24X)$, and only odd inverse powers occur. Substitution cancels the diagonal and the constants in $\log(v_i/d_i)$, giving the claimed coefficients. The next midpoint and Stirling coefficients are analytic on interior compacts with bounded remainders there. Globally $Nt_i,N(1-t_i)\ge1/2$, so the Stirling errors after the leading terms are bounded. The divided difference of $z$ is positive and smooth. The variation in $y$ of $\log(z(t_i)+z(y))$ is at most $O(\log N)$ even at contact. The elementary variation bound for midpoint sums gives the global estimate.
\end{proof}

\subsection{Quadrature with a weight}
Fix an interior fraction and choose a closed interval $U\Subset\I^\circ$ slightly wider than its band. All nearby bands lie in the interior of $U$. For $d=m/N$ put
\[
 I_m[f]=\frac1{m!}\int_{U^m}
 \frac{\prod_{i<j}(y_i-y_j)^2}{\prod_{i,j}(y_i+y_j)}
 \exp\left(\sum_{i=1}^m[NV(y_i)+f(y_i)]\right)\prod_i\dd y_i .
\]
We suppress $d$ in this notation. The walls are the two endpoints of $U$.

The following estimate compares partition functions relatively. An absolute quadrature error for each matrix entry would not control the logarithm of a small minor.
\begin{lemma}\label{replace}
For analytic $b$, uniformly in a neighborhood of the chosen fraction,
\begin{equation}\label{four}
 T_l=\sum_i b(x_i)+\log I_m[-b+\chi/N]-\log I_m[\chi/N]+O(N^{-2}).
\end{equation}
With $\chi/N$ replaced in both places by $\chi/N+\chi_3/N^3$ the error is $O(N^{-4})$. Separately, the unweighted inverse sum equals $(4\pi^2)^{-m}I_m[\chi/N+\chi_3/N^3]$ up to a relative $O(N^{-4})$.
\end{lemma}
\begin{proof}
We give the uniformity details of the quadrature argument in \cite[Section 6.1]{grid}. The estimates below apply to every bounded real analytic tilt on a common complex neighborhood, with a common bound there.

\textbf{Step 1. Concentration before changing the measure.}
The log density at scale $N^2$ is governed by $\eta(V)-I(\eta)$ at mass $d$. Its maximizer is $\eta_d$, even without the cap on $U$, by the level inequality and strict positivity of the energy. For the latter, in logarithmic coordinates,
\[
 G(e^x,e^y)=2\sum_{j\ge0}\frac{e^{-(2j+1)|x-y|}}{2j+1}.
\]
Each summand has positive Fourier transform, and the first is strictly positive definite. Truncation and passage to the limit give the assertion for finite energies.

For the fully discrete law and for mixed laws with each label either summed or integrated inside $U$, the empirical measure scaled by $1/N$ lies outside a prescribed weak neighborhood of $\eta_d$ with probability at most $e^{-cN^2}$. Indeed, truncate $G$ from above in the energy for the upper bound. The diagonal then costs $O(N)$ for fixed cutoff. At contact assign zero at the corner for lower semicontinuity. To see why this convention is harmless, any interval $[0,\delta]$ contains at most $N\delta/\min z'+1$ grid nodes. Occupied labels are distinct since a repeated node has zero weight. Thus every limiting empirical measure assigns zero mass to the corner. Continuous variables, when present, stay in $U$ away from zero. If no uniform loss held outside the neighborhood, one could take a weakly convergent sequence of near maximizers with convergent masses. Passing first to the limit with fixed cutoff and then increasing the cutoff would produce a second maximizer at the limiting mass. This contradicts uniqueness and continuity of the equilibrium in mass. The factors omitted in this estimate cost $O(N\log N)$ in the logarithm by Lemma~\ref{diag}.

For the lower bound take equal-mass quantiles in the parameter coordinate. Strict slack gives successive distances at least $(1+\kappa)/N$ for some $\kappa>0$. Round discrete labels to their nearest nodes and allow continuous labels intervals of radius $\kappa/(8N)$, decreasing $\kappa$ if necessary. Distances of ranks $j$ apart remain at least $c j/N$. The singular part at distances below $\delta$ costs at most
$O(N^2\delta(1+|\log\delta|)+N\log N)$ by summing $\log(CN/j)$. The volume and factorials cost $O(N\log N)$. This proves concentration, also with one label removed.

\textbf{Step 2. Discard exterior nodes.}
Fix all labels except the one to be inserted. Call them typical if their empirical measure lies in the weak neighborhood chosen in Step 1. Up to a uniform $O(\log N/N)$ the normalized insertion logarithm is
\[
 V(x)-\frac{2}{N}\sum_{j<m}G(x,y_j).
\]
Truncating $G$ from above gives an upper bound for this expression. The limiting measure stays a positive distance from the exterior of $U$, so the cutoff can be chosen large enough to preserve the strict exterior gap. By shrinking the weak neighborhood, the exterior bound then holds with half the gap for every typical configuration.

The denominator requires a lower bound, so truncation alone no longer suffices. For a lower bound inside the band take a fixed interior subinterval. At least $cN$ nodes remain unoccupied by slack and weak proximity. Average the insertion logarithm over them. For each other label the excess singular part past a distance cutoff $\delta$ is bounded in this average by $C\delta(1+|\log\delta|)+O(\log N/N)$ by the same rank estimate. The truncated part is uniformly close to the equilibrium potential. Jensen's inequality therefore gives a denominator exponentially larger than the exterior contribution. A bounded tilt changes the conditional comparison by at most $e^{2\|f\|_\infty}$. Atypical labels are negligible by Step 1, and summing over the possible exterior labels costs at most $m$. We may now apply the interior expansion of Lemma~\ref{diag}. A log error of $O(N^{-5})$ per node gives $O(N^{-4})$ for the sum, by positivity.

\textbf{Step 3. Replace a single sum.}
Round the parameter walls to cell boundaries. For remaining real coordinates $y_j$, the integrand in the parameter variable is
\[
 H_1(t)=\frac{z'(t)}{2z(t)} e^{NV(z(t))+f(z(t))}
 \prod_{j<m}\left(\frac{z(t)-y_j}{z(t)+y_j}\right)^2 .
\]
The contour integral of $-\pi\tan(\pi Nt)H_1(t)/(2\pi\ii)$ over the boundary of a rectangle of heights $\pm \epsilon_0$ is its midpoint sum with mesh $1/N$. On the vertical sides the tangent is bounded and the level gap persists for small $\epsilon_0$ by upper semicontinuity. On the horizontal sides the tangent factor $-\pi\tan(\pi Nt)$ differs from $\mp\ii\pi$ by $O(e^{-2\pi Nh})$. If $\rho$ is the hole density in the parameter coordinate, the limiting maximum of $N^{-1}\log|H_1|$ there is bounded by
\[
 S(s)+2\pi \epsilon_0\|\rho\|_\infty+O(\epsilon_0^2).
\]
Indeed the smooth real parts change by $O(\epsilon_0^2)$ and the singular logarithm contributes at most $\|\rho\|_\infty\int_\R\log(1+\epsilon_0^2/u^2)\dd u=2\pi \epsilon_0\|\rho\|_\infty$. Choose $\epsilon_0$ first using $\|\rho\|_\infty<1$, then choose the weak neighborhood using continuity on the horizontals. Deformation back to the real interval gives the integral with exponentially small relative error. For the denominator apply Jensen on a fixed interior interval of the band, where the averaged logarithm is continuous in each other coordinate.

\textbf{Step 4. Iterate.}
Restrict consecutive mixed laws to the same typical set of the remaining labels. Each loses a relative $O(e^{-cN^2})$ by Step 1. Step 3 compares their restricted integrals with ratio $1+O(e^{-cN})$. There are at most $N$ replacements. Restoring the walls costs exponentially little by the same exterior gap and the continuous Jensen bound. This proves the refined assertion. Dropping $\chi_3/N^3$ costs $O(N^{-2})$.
\end{proof}

\section{The tilted loop equation}\label{loop}
The first correction to the logarithm of a partition function need not survive in a single eigenvalue. We nevertheless need to resolve it as a smooth function of mass. Otherwise a difference of two unknown errors can be as large as the term we want.

Write $\sigma=\sigma_d=\eta_d/d$, $P=m^{-1}\sum_i\delta_{y_i}$, $\xi=P-\sigma$ and $X_a=\xi(a)$ for a test function $a$. Expectations below have density proportional to the integrand of $I_m[F]$ for a real tilt $F$. We work on common complex neighborhoods of $U$, shrinking them a finite number of times.

\subsection{Inverting the drift}
For the background on fluctuations of linear statistics and one-cut expansions, see Johansson \cite{joh} and Borot and Guionnet \cite{bg}. We need uniform estimates as the mass varies and a specific convention for the diagonal of the interaction.

A change of the integration variables will produce a linear term in $\xi$. We choose its vector field so that this term is exactly the desired test.
\begin{lemma}\label{inv}
For analytic $a$ there is an analytic $h_a$ satisfying on $U$
\[
 h_a V'/d+2Q_{h_a}\sigma=a-\mu_s(a),\qquad
 Q_h(x,y)=\frac{h(x)-h(y)}{x-y}-\frac{h(x)+h(y)}{x+y},
\]
where $Q_h\sigma$ integrates the second variable. The map $a\mapsto h_a$ is bounded from a larger analytic sup norm to a smaller one, locally uniformly in $d$.
\end{lemma}
\begin{proof}
On the band the coefficient of $h_a(x)$ vanishes by the differentiated equilibrium equation. What remains is
$-4x\,\pv\int h_a(y)\dd\sigma(y)/(x^2-y^2)$.
Writing $\sigma'(y)$ for the density, the inversion in Lemma~\ref{motion} gives
\[
 h_a(y)\sigma'(y)=\frac{2y}{\pi}\sqrt{\varpi(y^2)}\,\mathcal J_a(y^2).
\]
The solvability condition $\alpha(J_a)=0$ is exactly the definition of $\mu_s(a)$. Cancel the square roots against the density of $\sigma$. The remaining denominator is nonzero on a sufficiently small neighborhood of the band, by positivity of the edge factors. Choose $U$ inside that neighborhood. The original divided-difference equation continues analytically across $U$, and Cauchy estimates bound the divided differences after any fixed loss of radius. The formula is analytic in mass by Lemma~\ref{motion}.
\end{proof}

\subsection{A starting bound and the boundary terms}
The loop equation improves a weak concentration estimate. It also requires control of the density at the two integration endpoints, which has a different exponential scale.
\begin{lemma}\label{tail}
For bounded analytic tilts and fixed $p\ge1$,
\[
 \EE|X_a|^p\le C_p\|a\|_{C^1(U)}^p(\log m/m)^{p/2}.
\]
Boundary integrals in integration by parts with a bounded vector field and finitely many bounded tests, divided by the partition integral, are $O(e^{-cm})$.
\end{lemma}
\begin{proof}
In logarithmic coordinates truncate the series for $2G$ at $m$ summands and call the result $K^{[m]}$. Its diagonal is $O(\log m)$ and the discarded convolution kernel has $L^1$ norm $O(m^{-1})$ by summing reciprocal squares. The density of $\sigma$ in these coordinates is uniformly bounded. Hence the error in the mixed energy against $\sigma$ is $O(m^{-1})$. Expanding the truncated energy about $\sigma$, the linear variation in the exponent is nonpositive up to this error by the level inequality. For a lower bound on the integral apply Jensen under $\sigma^{\otimes m}$, using its bounded density relative to $\dd x/(2x)$. The tilt costs $O(m)$ in the log. Thus
\[
 \Pr\{K^{[m]}[\xi,\xi]>t^2\}
 \le\min(1,\exp(-m^2t^2/2+Cm\log m)),
\]
where brackets mean integration in both variables, with the measures transported to logarithmic coordinates. The first summand alone has Fourier transform $8/(1+\omega^2)$ in the convention $e^{-\ii\omega x}$. Fourier Cauchy--Schwarz, with a compactly supported $H^1$ extension of the test, bounds $|X_a|$ by $C\|a\|_{C^1}\sqrt{K^{[m]}[\xi,\xi]}$. Integration of the tail proves the moment estimate.

To bound the density at an endpoint $e$ of $U$, condition on the other $m-1$ labels. Relative to $\dd x/(2x)$ the conditional density is proportional to $\exp H_e(x)$, where
\[
 H_e(x)=m V(x)/d+F(x)-2\sum_{j<m}G(x,y_j).
\]
The endpoint lies a positive distance from the band. Truncation therefore gives $H_e(e)/m\le S(s)/d-c_0$ when the other labels are sufficiently close to equilibrium. For the denominator, the bounded density of $\sigma$ relative to the reference measure and Jensen's inequality give
\[
 \int_U e^{H_e(x)}\frac{\dd x}{2x}
 \ge C^{-1}\exp\left\{\frac{m}{d}\sigma(V)+\sigma(F)
                  -2\sum_{j<m}G\sigma(y_j)\right\}.
\]
Since $G\sigma$ is continuous, the exponent divided by $m$ is at least $S(s)/d-c_0/2$ after shrinking the neighborhood and taking $m$ large. This gives $O(e^{-cm})$. For all labels the same Jensen bound and $G\ge0$ give at worst $e^{Cm}$. Atypical remaining labels have probability $O(e^{-c'm^2})$ by the tail bound applied to a finite set of smooth tests defining a weak neighborhood, since deleting one point changes bounded averages by $O(1/m)$. Summing the boundary terms costs only a polynomial factor.
\end{proof}

\subsection{The hierarchy}
The cancellation on the diagonal fixes the order of the bias. We retain the derivative of every other test because it determines the covariance.

Put $Q_a^*=Q_{h_a}$ and $Y=\prod_{i=2}^p X_{a_i}$, with $Y_{\hat i}$ denoting omission of the indicated factor. To display the conclusion first, for $F=\zeta f$, $0\le\zeta\le1$, we will prove
\begin{equation}\label{five}
 \log\frac{I_m[f]}{I_m[0]}=m\sigma(f)+B_d(f)+m^{-1}\D_d(f)+O(m^{-2}).
\end{equation}

\begin{lemma}\label{hier}
Uniformly for fixed $p$ and bounded analytic tests on a common neighborhood,
\begin{align}
 \EE(YX_a)={}&-\EE\big(YQ_a^*[\xi,\xi]\big)
 -m^{-1}\EE\big(YP(h_a F')\big)\notag\\
 &-m^{-2}\sum_{i=2}^p\EE\big(P(h_a a_i')Y_{\hat i}\big)+O(e^{-cm}).
 \label{six}
\end{align}
For each fixed $p$ the left side is $O(m^{-p})$.
\end{lemma}
\begin{proof}
\textbf{Step 1. Differentiate the density.}
Integrate the divergence of the vector field with components $Y h_a(y_j)$ against the density, including differentiation of that density. For $h=h_a$, the off-diagonal logarithms give $\sum_{i\ne j}Q_h(y_i,y_j)$. The Jacobian and $\prod_j(2y_j)^{-1}$ supply exactly
\[
 \sum_j(h'(y_j)-h(y_j)/y_j)=\sum_j Q_h(y_j,y_j).
\]
Thus after division by $m^2$ the untilted drift is $P(hV'/d)+Q_h[P,P]$. Its constant part vanishes by equilibrium, and its linear part is $X_a$ by Lemma~\ref{inv}. The tilt contributes $P(hF')/m$. Differentiating a factor of $Y$ gives $a_i'(y_j)/m$ before summation. Moving these terms to the right gives \eqref{six}, with Lemma~\ref{tail} controlling the boundary.

\textbf{Step 2. Estimate mixed expectations.}
Let $a_p(\rho)$ denote the supremum of absolute expectations of products of $p$ centered tests of analytic norm at most one in the $\rho$-neighborhood of $U$. Set $a_0=1$ and ignore terms with negative indices. For $\rho'<\rho$ the case $p=1$ reads
\[
 a_1(\rho)\le C\{a_2(\rho')+m^{-1}(1+a_1(\rho'))+e^{-cm}\}.
\]
Indeed $P(h_aF')=\sigma(h_aF')+X_{h_aF'}$, and on an intermediate contour $\Gamma$ enclosing the smaller neighborhood,
\[
 \EE Q_a^*[\xi,\xi]=
 \frac1{(2\pi\ii)^2}\int_{\Gamma^2}Q_a^*(z_1,z_2)
 \EE\left[X_{(z_1-\cdot)^{-1}} X_{(z_2-\cdot)^{-1}}\right]\dd z_1\dd z_2 .
\]
Both resolvents are bounded on the smaller neighborhood. Inserting $Y$ under the same contours and splitting each $P$ into its mean reference and deviation gives for $p\ge2$, with right side at $\rho'$,
\[
 a_p(\rho)\le C_p\{a_{p+1}+m^{-1}(a_{p-1}+a_p)
 +m^{-2}(a_{p-2}+a_{p-1})+e^{-cm}\}.
\]

\textbf{Step 3. Close the estimates.}
Choose increasing radii $\rho_0<\cdots<\rho_6$ in the available neighborhood. Lemma~\ref{tail} and H\"older give $a_p(\rho_0)=O(m^{-2p/5})$ for $p\le10$. At radius $\rho_j$ the exponent is at least
\[
 \min\{p,2(p+j)/5\},\qquad 1\le p\le10-j .
\]
In fact a step to $p+1$ gains $2/5$, and a step to $p-1$ with $m^{-1}$ gains $3/5$ before the cap $p$. The two terms with $m^{-2}$ gain at least $6/5$ before that cap. This proves the induction, giving $a_p=O(m^{-p})$ for $p\le4$. For any fixed larger target $p_0$ start with $p_0+\lceil3p_0/2\rceil$ tests and use $\lceil3p_0/2\rceil$ steps. All losses of radius are fixed independently of $m$.
\end{proof}

\subsection{Integrating the tilt}
We now separate the term that reaches the individual level from the term that controls its error. Only smooth dependence on mass will be needed for the latter.
\begin{lemma}\label{exp}
Equation \eqref{five} holds with $B_d(f)=-\sigma(h_f f')/2=\B(1-d;f)$. The polynomial $\D_d$ consists of homogeneous terms of degrees one and three. The remainder admits a refinement $m^{-2}D_{2,d}(f)+O(m^{-3})$ with smooth coefficients.
\end{lemma}
\begin{proof}
Let $C(a,c)=-\sigma(h_a c')$ and $A_F(a)=C(a,F)$. At $p=1$, \eqref{six} first gives $\EE X_a=A_F(a)/m+O(m^{-2})$. At $p=2$ the quadratic kernel term is $O(m^{-3})$ by the mixed bound. Hence
\[
 \EE X_a X_c=m^{-2}H_F(a,c)+O(m^{-3}),\qquad
 H_F=A_F\otimes A_F+C .
\]
In particular $C$ is symmetric by taking $F=0$. Using the same two contours for the kernel, a second substitution at $p=1$ gives
\[
 \EE X_a=\frac{A_F(a)}m+
 \frac{-H_F[Q_a^*]-A_F(h_aF')}{m^2}+O(m^{-3}).
\]
Integrate $m\EE P(f)$ over $\zeta$ with $F=\zeta f$. The result is \eqref{five}, with
\[
 \D_d(f)=-C[Q_f^*]-\tfrac13\big\{(A_f\otimes A_f)[Q_f^*]+A_f(h_f f')\big\}.
\]
Here a bilinear functional acts on a kernel through the double contour formula above. Substitution of $t=y^2$ in $-\sigma(h_f f')/2$ proves \eqref{three}.

For the refinement, at $p=3$ use the displayed first and second moments on the right of \eqref{six}. The fourth moment is $O(m^{-4})$, so this determines the third moment through $m^{-3}$ with error $O(m^{-4})$. At $p=2$ use that third moment, the second moment through $m^{-2}$ and the first through $m^{-2}$. At $p=1$ use the resulting second moment through $m^{-3}$ and the first through $m^{-2}$. The error is again $O(m^{-4})$. Integration gives the assertion. Every substitution takes place on a fresh, fixed larger radius for the tests. The coefficients are analytic in mass by the fixed-contour representations and Lemma~\ref{motion}. For $F=0$ the order $m^{-3}$ term in the first moment vanishes, since the third moment at that order uses only the leading first moment, which is zero.
\end{proof}

\section{Extracting the numbered eigenvalue}\label{roots}
The two characteristic determinants have zeros separated on a multiplicative scale. A common normalization keeps the relevant zeros near one. The main issue is that replacing either zero by one separately does not have the required accuracy.

\subsection{Local coefficients}
Returning to the midpoint function $\chi$ of Lemma~\ref{diag}, write $B_d(f,g)$ for polarization, with $B_d(f,f)=B_d(f)$. Lemmas~\ref{replace} and \ref{exp} give at $s=l/N$, $d=1-s$,
\begin{equation}\label{seven}
 T_l=\sum_i b(x_i)+N H_b(s)+\B(s;b)+N^{-1}D_b(s)+O(N^{-2}),
\end{equation}
where
\[
 H_b(s)=-\eta_{1-s}(b),\quad H_b'=L,\qquad
 D_b(s)=\D_d(-b)/d-2B_d(b,\chi).
\]
The mean of $\chi/N$ cancels exactly. The refined versions give a smooth $N^{-2}$ coefficient with $O(N^{-3})$ remainder. A finite cover gives uniform bounds on compact intervals. In particular the $N^{-1}$ term in \eqref{seven} is smooth, a property that a bare estimate of order $N^{-1}$ would not give.

Fix compact intervals $K\subset\operatorname{int} K_+\subset K_+\subset(0,1)$. Set
\[
 r_l=E_l(1)/E_{l-1}(1),\qquad
 \eps_N=\sup_{l/N\in K_+}|\log(r_{l+1}/r_l)+S'(l/N)|.
\]
By \cite[Sections 5.4 and 6.3]{grid},
$\log r_l=\log(2\pi)-NS((l-1/2)/N)+o(1)$ uniformly there, enlarging the compact slightly if needed. Thus $\eps_N=o(1)$.

From now on $s=s_k\in K$, $\tau=S'(s)$, $\mathsf q=e^{-\tau}$ and
$\ell=L(s;b)+\partial_s\B(s;b)/N$. For $-k\le i\le N-k$ define
\[
 a_i^{(N)}=\frac{E_{k+i}(1)}{E_k(1)r_k^i},\quad
 \delta_i=T_{k+i}-T_k-i\ell,\qquad J_i=i(i+1).
\]
The normalized Laurent polynomials are
\[
 P_N(y)=\sum_i(-y)^i a_i^{(N)},\qquad
 P_N^w(y)=\sum_i(-y)^i a_i^{(N)}e^{\delta_i}.
\]

We first compare the two sums on annuli. The tails require an estimate independent of the local Taylor expansion.
\begin{lemma}\label{laurent}
On each compact annulus in $0<|y|<\infty$, uniformly for $s\in K$,
\begin{align*}
 P_N(y)&=P_s(y)+O(\eps_N+N^{-1}),&
 P_s(y)&=\sum_{i\in\Z}(-y)^i \mathsf q^{J_i/2},\\
 P_N^w(y)-P_N(y)&=\frac{L'(s;b)}{2N}\mathcal Y_s(y)+O(\eps_N/N+N^{-2}),&
 \mathcal Y_s(y)&=\sum_{i\in\Z}(-y)^i \mathsf q^{J_i/2}J_i .
\end{align*}
The estimates hold also for any fixed number of derivatives.
\end{lemma}
\begin{proof}
\textbf{Step 1. Control the unweighted array.}
The logarithms of $a_i^{(N)}$ vanish at $-1,0$ and have second differences $\log(r_{k+i+1}/r_{k+i})$. On $|i|\le c_0 N$ choose $c_0>0$ small enough to stay in $K_+$. Summing twice and using smoothness of $S'$ gives
\[
 \left|\log a_i^{(N)}+\tau J_i/2\right|
 \le C\left((1+|i|)^2\eps_N+(1+|i|)^3/N\right).
\]
Since $\min_{K_+} S'>0$, both arrays are bounded by $Ce^{-ci^2}$. The inequality $|e^a-e^b|\le\max(e^a,e^b)|a-b|$ for real $a,b$ therefore proves the first estimate in this window.

\textbf{Step 2. Compare the weighted array.}
The two arguments in \eqref{seven} are $s+(i+1/2)/N$ and $s+1/(2N)$. Their squared offsets differ by $J_i/N^2$. Taylor's formula gives
\[
 \delta_i=\frac{L'(s;b)}{2N}J_i+O((1+|i|)^3/N^2),
 \qquad |\delta_i|\le C(1+i^2)/N .
\]
The error in replacing $e^{\delta_i}-1$ by $\delta_i$ is bounded by $\delta_i^2 e^{|\delta_i|}/2$. Against the Gaussian bound in Step 1 this costs $O(N^{-2})$ after summation. Replacing the array in the linear term costs $O(\eps_N/N+N^{-2})$.

\textbf{Step 3. Bound the remote indices.}
Newton's inequalities make $r_l$ nonincreasing. The decay already accumulated at either end of the window bounds all farther coefficients by $Ce^{-c'N^2}$. Since principal minors are positive, $|T_l|\le N\|b\|_\infty$. On a compact annulus the resulting exponential loss of order $e^{CN}$ is harmless. Derivatives follow by working on a slightly larger annulus.
\end{proof}

\subsection{The root and its index}
The limiting series chooses the index through winding numbers, as in the filling-fraction argument of \cite[Section 6]{model}. Pairing terms at its zero then removes the possible extra first-order correction.
\begin{proof}[Proof of Theorem~\ref{strong}]
Jacobi's triple product gives
\[
 P_s(y)=\prod_{m\ge1}(1-\mathsf q^m)(1-y\mathsf q^m)(1-y^{-1}\mathsf q^{m-1}).
\]
In particular $P_s'(1)=\prod_{m\ge1}(1-\mathsf q^m)^3$ is uniformly positive. Let $r=\sqrt{\max_{s\in K}\mathsf q}<1$. The winding numbers on circles of radii $r,r^{-1}$ are $-1,0$, respectively, by the product. Uniform nonvanishing on both circles transfers the counts to both polynomials by Lemma~\ref{laurent}. Each has a pole of order $k$ at zero and its zeros are positive by the characteristic determinant identity. Thus there are $k-1$ zeros inside the first circle and $k$ inside the second. The intervening roots are exactly
\[
 y_N=r_k/\lambda_k(1),\qquad y_N^w=r_k e^\ell/\lambda_k(w).
\]
Both approach one uniformly, and $y_N=1+O(\eps_N+N^{-1})$ by the derivative bound.

The involution $i\mapsto-1-i$ preserves $J_i$ and reverses the sign of $(-1)^i$. Hence $\mathcal Y_s(1)=0$. Evaluating the difference of the polynomials at $y_N$ now gives
\[
 |P_N^w(y_N)|\le C\big(N^{-1}|y_N-1|+\eps_N/N+N^{-2}\big).
\]
The real derivative of $P_N^w$ is bounded below in a fixed neighborhood of one. The mean value theorem gives $|y_N^w-y_N|=O(\eps_N/N+N^{-2})$. Taking logarithms and using $g_k(b)=\ell+\log y_N-\log y_N^w$ proves \eqref{two}.
\end{proof}

\section{The bottom without a shrinking-band expansion}\label{bottom}
The analytic neighborhoods used above may deteriorate as $s$ tends to one. In that regime we only need to show that all relevant inverse eigenvalues are large enough to ignore coordinates away from $x_*$. A block of well-spaced nodes supplies the required lower bound.

The following estimate uses only the inverse formula and interlacing. It holds even when the number of selected nodes grows almost linearly.
\begin{lemma}\label{block}
Let $R=K_N(1)^{-1}$ and $V_*=V(x_*)$. For $m=o(N)$, $m\ge1$, in decreasing order,
\[
 NV_*-O\big(m\log(eN/m)+\log N\big)
 \le\log\lambda_m(R)\le NV_*+O(\log N).
\]
\end{lemma}
\begin{proof}
\textbf{Step 1. Locate a block.}
Lemma~\ref{diag} and $R_{ii}=v_i/(8\pi^2 x_i)$ give
$\log R_{ii}=NV(x_i)+O(\log N)$ uniformly, since $x_i\ge c/N$. The trace gives the upper bound. Put $r_0=\sqrt{m/N}$. Choose $m$ equally spaced targets in $[x_*-r_0,x_*+r_0]$, using the center for $m=1$, and round to nearest nodes. The mesh is $O(1/N)=o(r_0/m)$, so the chosen points $y_i$ satisfy $|y_i-y_j|\ge c r_0|i-j|/m$. Taylor's theorem gives $NV(y_i)\ge NV_*-Cm$.

\textbf{Step 2. Bound the smallest eigenvalue of the block.}
After removing diagonal square roots and conjugating by signs, the inverse Cauchy formula \cite{sch} gives $\Gamma_{ij}=2\sqrt{y_i y_j}/(y_i+y_j)$. Indeed the inverse entries of an unweighted Cauchy matrix are products of two one-index factors divided by $y_i+y_j$, and the same diagonal factorization survives restriction. By the complementary minor formula on this block,
\[
 (\Gamma^{-1})_{ii}=\prod_{j\ne i}\left(\frac{y_i+y_j}{y_i-y_j}\right)^2
 \le\left(\frac{(C_0m/r_0)^{m-1}}{(i-1)!(m-i)!}\right)^2 .
\]
Since $\binom{m-1}{i-1}\le2^{m-1}$, the factorial bound gives
$\log\operatorname{tr} \Gamma^{-1}\le C_1m\log(eN/m)$. The smallest eigenvalue of the original block is at least its smallest diagonal entry divided by $\operatorname{tr}\Gamma^{-1}$. Interlacing gives the lower bound for $\lambda_m(R)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lead}]
For $m=N-k+1=o(N)$ project onto the coordinates in any fixed neighborhood of $x_*$ using $\Pi$. Uniqueness of the maximum gives
\[
 \operatorname{tr}((1-\Pi)R(1-\Pi))\le e^{N(V_*-\gamma_0)}
\]
for some $\gamma_0>0$ and large $N$. Factor the cross block through $R^{1/2}$ and bound each factor by its Hilbert--Schmidt norm. With the trace upper bound this gives $\|R-\Pi R\Pi\|\le e^{N(V_*-\gamma_0/3)}$. The weighted inverse is $W_b^{-1/2}R W_b^{-1/2}$ with $W_b=\diag(w(x_i))$, so the same estimate holds up to a fixed factor. By Lemma~\ref{block} and min--max, both $m$th eigenvalues are $e^{NV_*+o(N)}$. Compression thus costs a relative $o(1)$.

For the compressed matrices the inverse eigenvalue ratio is between the minimum and maximum of $1/w$ on the selected nodes, by applying min--max after moving the diagonal weight between two square roots of the block. Let the neighborhood shrink after taking the limit and invert the eigenvalues. The ratio tends to $w(x_*)$. The shrinking support of $\mu_s$ gives the same limit for $e^{L(s;b)}$.

On interior compacts approximate continuous $b$ uniformly by polynomials. Changing $b$ by at most $\epsilon$ changes $g_k$ by at most $\epsilon$ by min--max for $K_N(1)^{1/2} W_b K_N(1)^{1/2}$. The average changes by at most $\epsilon$ as well. Apply Theorem~\ref{strong} and then let $\epsilon$ decrease to zero. Any violating sequence with $s_k\ge\delta$ would have a subsequence converging to an interior fraction or to one. Both cases have been excluded.
\end{proof}

\section{What happens at the next order?}\label{parity}
A change from $b$ to $-b$ separates the leading average from the quadratic correction. To justify this diagnostic one order further, we need slightly more information about the unweighted array. We obtain it from a continuous theorem at a single fixed value of the mass in each local calculation.

\subsection{A fixed reference mass}
The quantity to control is a second difference in the order of a minor. An expansion given only up to a bounded remainder would not suffice.
\begin{lemma}\label{second}
On interior compact intervals,
\[
 \log(r_{l+1}/r_l)=-S'(l/N)+O(N^{-2}).
\]
\end{lemma}
\begin{proof}
\textbf{Step 1. Verify the continuous hypotheses.}
For fixed $d_0$ and fixed $U$ as in Section~\ref{quad}, interpret $I_m[0]$ with $N=m/d_0$ real. In the convention of \cite{bgk} with $\beta=2$ and two-body exponent $\frac12\sum_{i,j}T(y_i,y_j)$ the smooth interaction is
\[
 T(x,y)=\frac{V(x)+V(y)}{d_0}-2\log(x+y).
\]
The diagonal is included. The compact interval $U$ lies strictly in the positive half-line. The field is analytic there by separating the local logarithmic integral of the analytic grid density, or by the decomposition in Lemma~\ref{diag}. Thus the interaction extends to a complex neighborhood. Confinement is automatic on the compact interval. In Hypothesis 2.1 the single filling fraction is exactly one for every $m$. The unique equilibrium is $\sigma_{d_0}$, with two regular soft edges and positive analytic density factor. The strict exterior level inequality gives Hypothesis 3.1 of \cite{bgk}. On zero-mass signed measures their quadratic form is $2I$, strictly positive for nonzero finite-energy variations by the exponential series in Section~\ref{quad}. This verifies Hypothesis 3.2. The analytic condition of Hypothesis 5.1 and the off-critical condition of Definition 2.6 hold by the same neighborhood and edge properties. There are no free filling fractions.

Put $\Phi(t)=\max_\sigma\{t\sigma(V)-I(\sigma)\}$ over probabilities on $U$ and
$C_m(d)=\log I_m[0]-m^2\Phi(1/d)$ at $N=m/d$. Corollary 7.2 of \cite{bgk}, through order two at this fixed parameter, gives
\[
 C_m(d_0)=c_1m+c_{\log}\log m+c_0+c_{-1}/m+O(m^{-2}).
\]
Here division by $m!$ cancels the $m\log m$ term by Stirling's formula. We need no value of any of the four constants. The leading coefficient follows also from Step 1 of Lemma~\ref{replace}.

\textbf{Step 2. Move the mass.}
The envelope inequalities give $\Phi'(1/d)=\sigma_d(V)$. With $m$ fixed the differentiated remainder is therefore
\[
 C_m'(d)=-m^2\EE_0 X_V/d^2
 = C[Q_V^*]/d^2+O(m^{-2}).
\]
The last equality uses the zero-tilt refinement in Lemma~\ref{exp}. Integrating over a fixed short mass interval replaces $c_0$ by a smooth function of $d$ and preserves the stated error. This step does not require a uniform theorem for varying interactions in \cite{bgk}.

\textbf{Step 3. Take the second difference.}
The tilt $\chi/N+\chi_3/N^3$ adds $\eta_d(\chi)+O(N^{-2})$ to $\log I_m[0]$ by Lemma~\ref{exp}. With $s=l/N$ the leading term is $N^2\Psi(s)$, where
\[
 \Psi(s)=d^2\Phi(1/d)=\eta_d(V)-I(\eta_d),\qquad
 \Psi'(s)=-S(s).
\]
The last identity follows by integrating the band level against $\partial_d\eta_d$. The determinant prefactor is independent of $l$ and the additional term $-m\log(4\pi^2)$ is affine. The centered second difference of $N^2\Psi$ is $-S'(s)+O(N^{-2})$. The log term and the smooth order-one terms have second differences $O(N^{-2})$, and the remaining errors are already that small. A finite cover completes the proof.
\end{proof}

\subsection{The odd coefficient}
We compute enough of the second correction to determine its parity. The cubic part can be isolated without evaluating a higher covariance.
\begin{proposition}\label{odd}
For analytic $b$ and $s=s_k$ on interior compact intervals,
\[
 g_k(b)=L(s;b)+\B'(s;b)/N+\mathcal A(s;b)/N^2+O(N^{-3}).
\]
The functional $\mathcal A$ is the sum of a linear and a cubic term in $b$. Its cubic part is $\partial_s[\D_{1-s}^{(3)}(-b)/(1-s)]$, where the superscript denotes homogeneous degree. It is not identically zero over the class.
\end{proposition}
\begin{proof}
\textbf{Step 1. Expand around the unweighted zero.}
Write $\iota=i+1/2$, $J=J_i$, and define the signed sum
$[f]=\sum_{i\in\Z}(-1)^i \mathsf q^{J_i/2}f_i$. Thus $[i]=P_s'(1)>0$. Lemma~\ref{second} gives
\[
 \log a_i^{(N)}=-\tau J/2+N^{-1} \upsilon_i+O(N^{-2}(1+|i|)^4),\qquad
 \upsilon_i=-S''(s)(\iota^3-\iota/4)/6.
\]
Indeed the second difference of $\upsilon_i$ is $-S''(s)\iota$ and it vanishes at $i=-1,0$. Hence
$\log y_N=N^{-1} u_1+O(N^{-2})$ with $u_1=-[\upsilon]/[i]$.
All expansions here may be summed with the indicated error. Restrict first to $|i|\le N^{1/10}$, where the Taylor remainders are bounded by the stated power of $N^{-1}$ times fixed polynomials in $|i|$, under a summable Gaussian envelope. The omitted tails are smaller than every power of $N^{-1}$ by Lemma~\ref{laurent} and its proof.

\textbf{Step 2. Pair the terms.}
The refined \eqref{seven} gives
\begin{align*}
 \delta_i&=N^{-1} \vartheta_i+N^{-2} \varsigma_i+O(N^{-3}(1+|i|)^4),\\
 \vartheta_i&=L'J/2,\qquad
 \varsigma_i=L''(\iota^3-1/8)/6+\B''J/2+D_b'i .
\end{align*}
Expanding $P_N^w(y_N)-P_N(y_N)$, the order $N^{-1}$ sum is $[\vartheta]=0$. At order $N^{-2}$ the terms $[\vartheta^2]$ and $[J]$ vanish by the same reflection. Since the derivative with respect to $\log y$ is $[i]+O(N^{-1})$ at both roots and between them, the shift $g_k-\ell$ has coefficient
\[
 \mathcal A(s;b)=D_b'(s)+
 \frac{[L''(\iota^3-1/8)/6+\vartheta_i(\upsilon_i+i u_1)]}{[i]} .
\]
This proves the parity and cubic formula. In particular the even part of $g_k$ is $\B'/N+O(N^{-3})$.

\textbf{Step 3. Show that the cubic term can survive.}
For this local argument take $z(t)=1/2+t$ and use the test $V$ on the integration interval only. The tilt $-V$ replaces $\beta_0=1/d$ by $\beta_0-1/m$ in $\Phi$. More generally the tilt $-\lambda V$ gives $\beta_0-\lambda/m$. The uniform expansion of $C_m$ in Lemma~\ref{second} shows that its contribution at order $m^{-1}$ is linear in $\lambda$. Taylor expansion of $m^2\Phi(\beta_0-\lambda/m)$ therefore gives
\[
 \D_d^{(3)}(-V)=-\Phi'''(1/d)/6.
\]
The local definitions of $\Phi$ agree for all sufficiently large $\beta_0$ because the bands shrink to $x_*$. One may use a single fixed interval around $x_*$ for the variational maximum there.

To see that $\beta_0\Phi'''(\beta_0)$ cannot be constant on this half-line, note that
\[
 \Phi(\beta_0)=\beta_0 V_*-\tfrac12\log \beta_0+O(1).
\]
A uniform probability on an interval of radius $\beta_0^{-1/2}$ about $x_*$ gives the lower bound by scaling. For the upper bound let $M_2$ be the second moment about $x_*$. On the fixed interval $V(x)\le V_*-c(x-x_*)^2$. Jensen gives $\iint\log|x-y|\dd\sigma(x)\dd\sigma(y)\le\frac12\log(2M_2)$, and $\log(x+y)$ is bounded. Maximizing $-c\beta_0M_2+\frac12\log(2M_2)$ gives the upper bound. A constant $\beta_0\Phi'''(\beta_0)$ would give a quadratic polynomial plus a multiple of $\beta_0^2\log \beta_0$, which is incompatible with this estimate.

Consequently the required derivative is nonzero at some interior mass. Although $V$ need not be analytic at the original grid endpoints, it is analytic on a neighborhood of the corresponding band. Approximate it there by real polynomials on a smaller complex ellipse, using its convergent Chebyshev expansion. The local cubic functional and its mass derivative are continuous in this norm by the contour formulas and analytic endpoint dependence. Some polynomial thus has nonzero cubic coefficient, and its exponential is an admissible global weight.
\end{proof}

\subsection{A numerical test of the cubic part}
For the Hilbert grid $z(t)=t$, take $b(x)=x+3x^2$. The tested matrix at amplitude $\lambda$ has entries
\[
 \frac{\exp\{\lambda(b(t_i)+b(t_j))/2\}}{i+j+1}.
\]
The weight acts on the sampled coordinates. Inserting it inside a moment integral would give a different matrix. Define
\[
 O_N(\lambda)=\frac{g_k(\lambda b)-g_k(-\lambda b)}{2},
 \qquad P_{3,N}=\frac{N^2}{6}\big(O_N(2)-2O_N(1)\big).
\]
Taking the odd part cancels the quadratic term. The remaining difference cancels both linear terms and multiplies the cubic term by $2^3-2=6$. Proposition~\ref{odd} therefore gives $P_{3,N}=\mathcal A^{(3)}(s_k;b)+O(N^{-1})$.

\begin{center}
\begin{tabular}{rrr}\toprule
$N$ & $P_{3,N}$ at $s_k=1/2$ & $P_{3,N}$ at $s_k=9/10$\\\midrule
35 & $-0.082630$ & $0.236241$\\
55 & $-0.109142$ & $0.236211$\\
75 & $-0.116286$ & $0.236206$\\
115 & $-0.120821$ & $0.236204$\\\bottomrule
\end{tabular}
\end{center}
Both fractions are exact midpoints for these sizes. The computation uses four spectra at $2N+40$ decimal digits and reproduces values reported by Claude. The values at $s_k=1/2$ converge more slowly in the observed range. These finite-size data do not prove nonvanishing for this particular polynomial. The existence argument above is independent of the table.

\section{Computing and testing the law}\label{tests}
There are two conventions to settle before comparing spectra. One is the background quadrature weight. The other is whether the sampling point is the center or the right endpoint of the index cell.

\subsection{Background weights and shifts of index}
For analytic $b_0$ subtract \eqref{two} at $b_0$ from the same formula at $b_0+b$. The leading term remains $L(s;b)$, while the first correction becomes
\[
 \partial_s\{\B(s;b_0+b)-\B(s;b_0)\}.
\]
For equal initial node weights take $b_0(x)=-\log z'(z^{-1}(x))$ up to a constant. If the leading term is evaluated at $k/N$, subtract $L'(k/N;b)/2$ from the correction coefficient. Both effects have the same scale as the coefficient being measured.

\subsection{A closed check on the quadratic form}
On $z(t)=a_0+t$, set $c=(a_0^2+(a_0+1)^2)/2$ and $R_0=((a_0+1)^2-a_0^2)/2$. For arbitrary positive band endpoints in the next calculation take $c=(A+D)/2$. Define $I_0=\alpha(t^{-1/2})$ and $U_0=\alpha(t^{1/2})$. For $b(x)=4x$,
\[
 L=4/I_0,\qquad \B=2(c-U_0/I_0).
\]
Indeed $J_b(t)=-1+1/(I_0\sqrt t)$. The identity
\[
 \int \varpi(t)\int\frac{J(r)-J(t)}{r-t}\dd\alpha(r)\dd\alpha(t)
 =\int(r-c)J(r)\dd\alpha(r)
\]
follows by scaling to $[-1,1]$. For the Chebyshev polynomial $T_j$ of degree $j\ge1$ the inner average becomes the second-kind polynomial $U_{j-1}$ by the three-term recurrence. Semicircle orthogonality on the left and arcsine orthogonality on the right give zero except at $j=1$, when both sides are $1/2$ in scaled coordinates. Constants vanish, and polynomial approximation with one derivative gives the identity.

For the linear grid the endpoint balance of \cite[Section 3.2]{grid} equates the two integrals of $1/\sqrt{D-A+y^2}$ up to $\sqrt{A-a_0^2}$ and $\sqrt{(a_0+1)^2-D}$. Thus the limits coincide and $A+D=2c$. The moment equation there, in physical units, gives
\[
 M=2\int x\dd\nu_s(x)=2\sqrt{(A-a_0^2)((a_0+1)^2-A)},\quad
 A,D=c\mp\sqrt{R_0^2-M^2/4}.
\]
Lemma~\ref{motion} yields $\dd s/\dd M=I_0/2$, with $s(0)=0$. This single integral and a scalar inversion determine the example in Section~\ref{intro}.

\subsection{Separating odd and even responses}
With $g^\pm=g_k(\pm b)$ put $e_N=N(g^++g^-)/2-\B'(s_k;b)$. Proposition~\ref{odd} gives $e_N=O(N^{-2})$ on compact interior intervals. The table uses $b=4x$ and $k=N/2$. All eigenvalues were computed directly at $3N+40$ decimal digits. The predictions use elliptic integrals and a five-point derivative in $M$.
\begin{center}
\begin{tabular}{rrrrr}\toprule
 &\multicolumn{2}{c}{$z(t)=t$}&\multicolumn{2}{c}{$z(t)=1/2+t$}\\
 $N$&$e_N$&$N^2e_N$&$e_N$&$N^2e_N$\\\midrule
24&$-0.010793$&$-6.22$&$-0.004571$&$-2.63$\\
48&$-0.002377$&$-5.48$&$-0.001047$&$-2.41$\\
72&$-0.001021$&$-5.29$&$-0.000453$&$-2.35$\\
96&$-0.000566$&$-5.21$&$-0.000252$&$-2.32$\\\bottomrule
\end{tabular}
\end{center}
At $N=96$ on the separated grid the odd response $(g^+-g^-)/2$ is about $3.946229$, compared with $L=3.946185$. In contrast to the quadratic term, an odd correction does not cancel in this comparison.

For a second check the separated grid is $z(t)=0.2+t$ with $w(z(t))=1+t$. The touching grid is $z(t)=t+0.8t^2$ with $w(z(t))=1+3t^2$. We use $2N+40$ decimal digits for the spectra, 160 arcsine nodes in \eqref{three} and a centered derivative with step $10^{-5}$ in $s$.
\begin{center}
\begin{tabular}{lrrrr}\toprule
Grid&$N$&$k$&$N(g^++g^-)/2$&$\B'(s_k;b)$\\\midrule
Separated&40&16&$-0.018632$&$-0.018534$\\
&80&32&$-0.018662$&$-0.018639$\\
&80&48&$-0.020131$&$-0.020125$\\
Touching&40&16&$-0.079044$&$-0.077811$\\
&80&32&$-0.078616$&$-0.078328$\\
&80&48&$-0.099194$&$-0.099127$\\\bottomrule
\end{tabular}
\end{center}
These computations test signs, normalization and convergence. They carry no certified rounding bounds.

\section{Limits of the law}
Three restrictions enter at different steps. The first concerns the spectral range, the second concerns sampling, and the third concerns the information required for extraction.

\paragraph{A fixed top index.}
Take $z(t)=1+t$, $w(x)=e^{8x}$ and $k=1$. Since $1/(x+y)\ge1/4$, the Rayleigh quotient of the vector with entries $\sqrt{w(x_i)}$ gives $\lambda_1(w)\ge\sum_i w(x_i)/(4N)$. The row sums of the unweighted matrix are at most $1/2$. Hence
\[
 \liminf_N g_1(b)\ge \log\frac{e^{16}-e^8}{16}>13.227 .
\]
On the other hand the linear-grid balance gives $c=5/2$. Jensen's inequality gives $L(s;8x)=8/I_0\le8\sqrt{5/2}<12.650$ for every $s$. Thus even the leading formula fails along this sequence. Direct diagonalization gives about $13.670$ and $13.671$ at $N=40,80$.

\paragraph{An oscillating weight.}
On $z(t)=t$ put $b_N(x)=\cos(2\pi Nx)$. It equals $-1$ at every midpoint, so $g_k=-1$ identically. For odd $N$ and $k=(N+1)/2$ the predicted average tends to zero by the Riemann--Lebesgue lemma for the fixed density of $\mu_{1/2}$. Uniform boundedness on the real axis cannot replace the fixed-weight assumption.

\paragraph{An uncontrolled remainder in a minor sum.}
Consider a diagonal positive matrix with entries $e^{-j}$, $1\le j\le N$. Multiply just the $k$th entry by $e^{1/N}$, with $k$ in the interior. The order is unchanged. Every principal minor changes by a factor between $1$ and $e^{1/N}$, so every log symmetric function changes by at most $1/N$. The individual log eigenvalue changes by exactly $1/N$. This example concerns the extraction step alone. It explains why \eqref{seven} resolves the order-$N^{-1}$ term as a smooth function.

\paragraph{Scope of the higher-order statement.}
The explicit second-order argument in Proposition~\ref{odd} uses the continuous expansion in addition to the inputs of Theorems~\ref{lead} and \ref{strong}. Its nonvanishing statement is existential. Constant weights have exactly zero corrections at every order.

\paragraph{Use of AI.}
ChatGPT assisted with derivations, drafting, revisions and numerical code. Claude reviewed the preceding English version, including Section~\ref{parity}, and independently reproduced the $N=8$ example, the separated-grid checks for $b=4x$ and the top-index example. Claude supplied the cubic test data reproduced here. The matching of the hypotheses of \cite{bgk} was not independently checked by Claude, nor were all constants in Lemmas~\ref{replace} and \ref{tail}. These checks are not formal verification or peer review.

\end{document}